\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[body={16cm,23cm},centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,esint}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,calc,positioning,patterns}
\usepackage[pdftitle={The local character of G-closure for nonconvex integral functionals},pdfauthor={M. Barchiesi},colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{restate}{Theorem 1.1}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T^n}
\newcommand{\M}{\mathcal M_{\T}}
\newcommand{\JJ}{\mathbb J}
\newcommand{\per}{\mathrm{per}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\SO}{SO}
\definecolor{ink}{RGB}{34,43,53}
\definecolor{slate}{RGB}{106,121,137}
\definecolor{teal}{RGB}{0,110,114}
\begin{document}

\title[The local character of $G$-closure]{The local character of $G$-closure \\ for nonconvex integral functionals}
\author{M. Barchiesi}
\address[M. Barchiesi]{Dipartimento di Matematica, Informatica e Geoscienze,
Universit\`a degli Studi di Trieste, Via Weiss 2 - 34128 Trieste, Italy.}
\email{barchies@gmail.com}
\date{13 December 2026}
\begin{abstract}
We characterize the effective energy densities of mixtures of finitely many
nonconvex materials with prescribed local volume fractions and common
two-sided $p$-growth, $1<p<\infty$. A density admits a realization by
$\Gamma$-convergence on every open subset if and only if, at almost every
point, it is a pointwise limit of homogenized densities of periodic mixtures
with the prescribed fractions. The proof uses continuity of periodic
homogenization under $\Gamma$-convergence on the unit cube. A single
periodic Lipschitz truncation controls competitors on supercells of
arbitrary size. We prove that the supercell values converge uniformly
over the growth class after normalization by $\max\{1,|\xi|^p\}$.
For two polyconvex materials occupying the triangular halves of a square,
the homogenized energy vanishes at zero and the minimum over all affine
slopes is positive on every finite supercell. We give matching bounds
for this minimum and for the error after quasiconvexification.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Which effective energy densities can be obtained by mixing a finite number
of materials in prescribed local proportions? Babadjian and
Barchiesi~\cite{BB2009} developed a localization approach for general
nonconvex constituents and established a periodic representation of the
local classes for convex constituents. We prove the local characterization
under common growth and coercivity assumptions alone.

Let $\Omega\subset\R^n$ be nonempty, bounded and open, $Q=(0,1)^n$, and $1<p<\infty$.
Let $W^{(1)},\ldots,W^{(N)}\colon\R^{m\times n}\to[0,\infty)$ be continuous
and satisfy the common two-sided $p$-growth bounds~\eqref{eq:growth}.
Write $\chi$ for the vector of characteristic functions of a measurable
partition and $W_\chi(x,\xi)=\sum_i\chi^{(i)}(x)W^{(i)}(\xi)$.
For a constant fraction vector $\theta$, let $G_\theta$ consist of the pointwise
limits of sequences of homogenized densities of $Q$-periodic mixtures
with $\int_Q\chi\,dx=\theta$.

\begin{theorem}[Local $G$-closure]\label{thm:gclosure}
Let $\theta\in L^\infty(\Omega;[0,1]^N)$ with $\sum_i\theta^{(i)}=1$
almost everywhere, and let $W^*$ be a nonnegative Carath\'eodory density
satisfying the same growth bounds. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item There is a sequence of partitions $\chi_k\overset{*}{\rightharpoonup}\theta$
in $L^\infty(\Omega;\R^N)$ such that for every open $A\subseteq\Omega$,
\[
 \left[u\mapsto\int_A W_{\chi_k}(x,\nabla u)\,dx\right]
 \xrightarrow{\Gamma}
 \left[u\mapsto\int_A W^*(x,\nabla u)\,dx\right]
\]
in the weak topology of $W^{1,p}(A;\R^m)$.
\item $W^*(x,\cdot)\in G_{\theta(x)}$ for almost every $x\in\Omega$.
\end{enumerate}
\end{theorem}

For constant fractions $\theta$, let $\mathcal G_\theta$ be the class
of homogeneous densities realized as in \textup{(i)}. The central
identification is
\begin{equation}\label{eq:introG}
 \mathcal G_\theta=G_\theta .
\end{equation}
The inclusion $\mathcal G_\theta\subset G_\theta$ is the main difficulty.
The convex proof uses equality of the one-cell and homogenized integrands,
which can fail for nonconvex energies \cite{Muller1987,BB2009,BG2010}.

\medskip
\noindent\textbf{Continuity of periodic homogenization.}
For a $Q$-periodic density $f$, let $c_j(f,\xi)$ be the infimum of the
mean energy over $\xi$-affine-periodic deformations on $jQ$, and set
$f_{\rm hom}(\xi)=\inf_{j\geq1}c_j(f,\xi)$.
Suppose the $f_k$ satisfy the common bounds~\eqref{eq:growth} and their
integral functionals $\Gamma$-converge on $Q$ in the weak $W^{1,p}$ topology
to the integral functional of a nonnegative Carath\'eodory density $f$
with uniform upper $p$-growth. After periodic extension,
Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:introcontinuity}
 (f_k)_{\rm hom}(\xi)\longrightarrow f_{\rm hom}(\xi)
 \qquad\text{for every }\xi\in\R^{m\times n}.
\end{equation}
For the upper bound we first fix the period. For the lower bound the
periods may diverge. A single truncation at a dyadic level on the rescaled
torus bounds the gradients independently of the period. Compactness gives
a uniform $\Gamma$-liminf comparison on the unit tiles. We glue the
comparison maps in thin collars at small cost per unit volume.

We apply \eqref{eq:introcontinuity} to the periodized partitions and
then correct their volume fractions. The same truncation controls the
change in all cell values, giving $\mathcal G_\theta\subset G_\theta$.
Periodic homogenization and a diagonal argument give the reverse inclusion.
Blow-up and reconstruction as in \cite[Theorem~3.5]{BB2009}, with convergence
on every open subset, yield the local equivalence.

\medskip
\noindent\textbf{Approximation by supercells.}
Corollary~\ref{cor:uniform} shows that the entire sequence $c_L(f,\xi)$
converges to $f_{\rm hom}(\xi)$ uniformly over the common growth class
and all matrices after division by $\max\{1,|\xi|^p\}$.
For a sequence as in Theorem~\ref{thm:main}, Corollary~\ref{cor:all-periods}
gives convergence of $c_j(f_k,\xi)$ to $c_j(f,\xi)$ uniformly in all
periods $j$ and locally uniformly in $\xi$.

Can finitely many periods give the exact energy after quasiconvexification?
Even two materials suffice for a counterexample. Write $\mathcal Q$ for
the quasiconvex envelope in the matrix variable.

\begin{theorem}[A two-phase mixture requiring arbitrarily large supercells]\label{thm:nostab}
Let $Q=(0,1)^2$. There are two frame-indifferent polyconvex densities $W_+,W_-\in\mathcal F(\alpha,4)$ for some common $\alpha$ with the following property. Assign $W_+$ and $W_-$ to the two triangles cut out by the diagonal $x_1=x_2$ in $Q$ and extend this mixture $f$ periodically. The two volume fractions are $1/2$. Then $f_{\rm hom}(0)=0$, and for each integer $L\geq1$ the minimum
\[
 \delta_L:=\min_{\xi\in\R^{2\times2}}c_L(f,\xi)
\]
is attained by an affine-periodic deformation on $LQ$. For constants $0<c\leq C$ independent of $L$, one has
\begin{equation}\label{eq:two-rate}
  c\,\frac{\dist(\sqrt2\,L,\Z)^2}{L^2}
  \leq \delta_L\leq c_L(f,0)
  \leq C\,\frac{\dist(\sqrt2\,L,\Z)^2}{L^2}.
\end{equation}
In particular $\delta_L>0$ for every $L$ and $c_L(f,0)\leq C/L^2$. The quasiconvex envelope of $c_L(f,\cdot)$ is bounded below by $\delta_L$ on $\R^{2\times2}$, and for every finite $J$,
\[
  \mathcal Q\!\left[\min_{1\leq j\leq J}c_j(f,\cdot)\right](0)
   \geq \min_{1\leq j\leq J}\delta_j>0=f_{\rm hom}(0).
\]
\end{theorem}

M\"uller's laminate illustrates the failure of the one-cell formula in nonconvex homogenization~\cite{Muller1987}. In \cite[Theorem~5]{BG2010} the one-cell energy has a positive minimum over all slopes and a period-two competitor attains the homogenized value at the chosen matrix. In Theorem~\ref{thm:nostab} the minimum stays positive at every finite period. The two wells have opposite Jacobian signs. This allows a zero-energy
deformation to fold the two triangles onto the same triangle.
The construction therefore does not impose orientation preservation. A unit lattice shift rotates its image by $2\pi\sqrt2$, precluding affine-periodicity on any integer supercell. Roots of unity give periodic approximations, and geometric rigidity on the triangles gives the matching lower bound in~\eqref{eq:two-rate}.

Sections~\ref{sec:notation}--\ref{sec:continuity} establish continuity.
Section~\ref{sec:gclosure} proves the local characterization,
Section~\ref{sec:finite} treats uniform convergence and
Section~\ref{sec:example} proves Theorem~\ref{thm:nostab}.

\section{Notation and preliminary statements}\label{sec:notation}

We follow the notation of \cite{BB2009}. The set $\Omega$ is a nonempty bounded open subset of $\R^n$, $Q=(0,1)^n$, and $\mathcal O(\Omega)$ denotes the family of open subsets of $\Omega$. We write $\mathcal L^n$ for Lebesgue measure, $\fint_E$ for the normalized integral on a measurable set of positive finite measure, and $\langle x\rangle$ for the componentwise fractional part of $x$. The symbol $\xi$ denotes an element of $\R^{m\times n}$. The symbols $\rightharpoonup$ and $\overset{*}{\rightharpoonup}$ denote weak and weak-star convergence, respectively.

Let $p\in(1,\infty)$ and $\alpha=(\alpha_1,\alpha_2,\alpha_3)\in(0,\infty)^3$. We denote by $\mathcal{F}(\alpha,p)$ the class of continuous functions $f:\R^{m\times n}\to[0,\infty)$ satisfying
\begin{equation}\label{eq:growth}
 \alpha_1|\xi|^p-\alpha_2\leq f(\xi)
 \leq\alpha_3(1+|\xi|^p)
 \qquad\text{for every }\xi\in\R^{m\times n}.
\end{equation}
The class $\mathcal{F}(\alpha,p,\Omega)$ consists of the Carath\'eodory functions $f:\Omega\times\R^{m\times n}\to[0,\infty)$ for which $f(x,\cdot)\in\mathcal{F}(\alpha,p)$ for almost every $x$. Constants denoted by $C$ may change from line to line; any dependence relevant to a limiting argument will be specified.

\subsection{\texorpdfstring{$\Gamma$}{Gamma}-convergence and periodic cell problems}

For $f_k\in\mathcal{F}(\alpha,p,Q)$ and a nonnegative Carath\'eodory density $f$ with uniform upper $p$-growth, set
\[
 F_k(u)=\int_Q f_k(x,\nabla u)\,dx,
 \qquad F(u)=\int_Q f(x,\nabla u)\,dx.
\]
Unless specified otherwise, $\Gamma$-convergence is sequential with respect
to the weak topology of $W^{1,p}$ on the indicated domain, with unrestricted
boundary values. Thus $F_k\xrightarrow{\Gamma}F$ means that the liminf
inequality holds along every weakly convergent sequence and that each map
admits a weakly convergent recovery sequence. We call convergence
\emph{localized} if the same sequence $\Gamma$-converges on every open
subset to the integral functionals given by a common density.
The localized compactness and integral representation theorems
\cite[Theorem~12.5]{BD1998}, \cite[Theorem~4.2]{Braides2006} provide such
convergence along a subsequence under~\eqref{eq:growth}.

\medskip
\noindent\textbf{Subsequences and localization.}
On a bounded Lipschitz open set $D$, the above notion is equivalent
under~\eqref{eq:growth} to $\Gamma$-convergence in strong $L^p(D;\R^m)$
after extending the functionals by $+\infty$ off $W^{1,p}$.
Indeed, a weakly converging $W^{1,p}$ sequence converges strongly in
$L^p$ by Rellich compactness. Conversely, for a strongly $L^p$-converging
sequence with finite energy liminf, pass to a subsequence attaining
that liminf. Coercivity bounds the gradients, so the subsequence
converges weakly in $W^{1,p}$ to the same limit. The same argument applies
to a strong $L^p$ recovery sequence of finite limiting energy.

In particular, if every subsequence admits a further subsequence with the
same localized integral limit, the full sequence converges to this limit
on every open set. First apply the metric subsequence criterion
\cite[Proposition~8.3]{DalMaso1993} on each smooth open set compactly
contained in the reference domain. For an arbitrary open subset $A$,
choose a smooth exhaustion $A_i\Subset A$, $A_i\uparrow A$.
Restriction and nonnegativity give the liminf inequality on $A$.
Given $u\in W^{1,p}(A;\R^m)$, take recovery sequences on $A_i$ matching
$u$ near $\partial A_i$ \cite[Proposition~11.7]{BD1998}. Extend them by
$u$ on $A\setminus A_i$. The added energy is bounded by
\[
 \alpha_3\int_{A\setminus A_i}(1+|\nabla u|^p)\,dx\longrightarrow0.
\]
A diagonal choice gives strong $L^p(A)$ convergence and the required
upper bound. Coercivity then gives weak $W^{1,p}(A)$ convergence.
We use this localized subsequence criterion throughout
Section~\ref{sec:gclosure}.

\medskip
\noindent\textbf{Stability under pointwise convergence.}
Suppose $g_k,g\in\mathcal F(\alpha,p,D)$ on a bounded open set $D$,
and that for every $x$ outside a single null set in $D$ the maps
$g_k(x,\cdot)$ are quasiconvex and $g_k(x,\xi)\to g(x,\xi)$ for every
$\xi$. Then
\[
 \left[u\mapsto\int_D g_k(x,\nabla u)\,dx\right]
 \xrightarrow{\Gamma}
 \left[u\mapsto\int_D g(x,\nabla u)\,dx\right].
\]
This follows from \cite[Remark~2.2(v)]{BB2009} on Lipschitz sets and
from the preceding exhaustion argument on arbitrary bounded open sets.

\medskip
\noindent\textbf{Periodic extension.}
Every integrand defined on $Q$ is extended periodically by
$f(y,\xi)=f(\langle y\rangle,\xi)$ for almost every $y$.
Values on the grid faces may be assigned arbitrarily within the growth bounds.
For $j\in\mathbb N=\{1,2,\ldots\}$ let $W^{1,p}_{\per}(jQ;\R^m)$
be the functions whose periodic extensions belong to
$W^{1,p}_{\rm loc}(\R^n;\R^m)$. Define
\begin{align}
 c_j(f,\xi)&:=\inf_{\varphi\in W^{1,p}_{\per}(jQ;\R^m)}
  \fint_{jQ} f(y,\xi+\nabla\varphi(y))\,dy,\label{eq:cell}\\
 f_{\rm cell}(\xi)&:=c_1(f,\xi),\qquad
 f_{\rm hom}(\xi):=\inf_{j\in\mathbb N}c_j(f,\xi).\label{eq:hom}
\end{align}
The auxiliary notation $c_j$ records a fixed supercell; $f_{\rm cell}$ and $f_{\rm hom}$ agree with \cite[(2.2)]{BB2009}. For integrands in $\mathcal{F}(\alpha,p,Q)$, the latter is the density furnished by periodic homogenization \cite[Theorem~2.5]{BB2009}. The trace condition for $\xi$-affine-periodic maps $u(y)=\xi y+\varphi(y)$ is
\[
 u(y+je_i)=u(y)+j\xi e_i.
\]

\begin{theorem}[Continuity of periodic homogenization]\label{thm:main}
Let $f_k\in\mathcal{F}(\alpha,p,Q)$, extended $Q$-periodically. Let $f$ be a nonnegative Carath\'eodory density on $Q$, extended periodically, such that $f(x,\xi)\leq C_f(1+|\xi|^p)$ for a.e. $x$ and every $\xi$. Suppose that
\[
 F_k\xrightarrow{\Gamma}F
 \qquad\text{in the weak topology of }W^{1,p}(Q;\R^m).
\]
Then, for every $\xi\in\R^{m\times n}$,
\begin{equation}\label{eq:main}
 (f_k)_{\rm hom}(\xi)\longrightarrow f_{\rm hom}(\xi).
\end{equation}
Moreover, for each fixed $j\in\mathbb N$,
\begin{equation}\label{eq:fixedmain}
 c_j(f_k,\xi)\longrightarrow c_j(f,\xi).
\end{equation}
\end{theorem}

The theorem applies in particular to the possibly inhomogeneous limits
provided by localized $\Gamma$-compactness. Its hypothesis concerns only
the unrestricted functionals on $Q$.

The cell values are independent of the choice of representing density on $Q$. Indeed, if $f$ and $g$ represent the same functional on every $u\in W^{1,p}(Q;\R^m)$, extend both $Q$-periodically. For every $U\in W^{1,p}(jQ;\R^m)$, summing the equality of the two functionals over the translated unit tiles gives
\[
 \int_{jQ}f(y,\nabla U)\,dy=\int_{jQ}g(y,\nabla U)\,dy.
\]
Hence $c_j(f,\xi)=c_j(g,\xi)$ for all $j,\xi$, and $f_{\rm hom}=g_{\rm hom}$.

\begin{corollary}[Homogeneous effective density]\label{cor:homogeneous}
Under the hypotheses of Theorem~\ref{thm:main}, if $f(x,\xi)=W^*(\xi)$ is independent of $x$, then
\[
 (f_k)_{\rm hom}(\xi)\longrightarrow W^*(\xi)
 \qquad\text{for every }\xi\in\R^{m\times n}.
\]
\end{corollary}

\section{Periodic Lipschitz truncation}\label{sec:decomposition}

On the flat torus $\T=\R^n/\Z^n$ we use normalized Lebesgue measure and the geodesic distance $d_{\T}$. The Hardy--Littlewood maximal operator $\M$ over centered balls satisfies, for $1<p<\infty$,
\begin{equation}\label{eq:maximal}
 \|\M q\|_{L^p(\T)}\leq C_{n,p}\|q\|_{L^p(\T)}.
\end{equation}
For $z\in W^{1,p}(\T;\R^m)$ put $g=\M(|z|+|\nabla z|)$ and $S_\lambda=\{g\leq\lambda\}$. For every $\lambda>0$ there is $T_\lambda z\in W^{1,\infty}(\T;\R^m)$ such that
\begin{equation}\label{eq:truncation}
 T_\lambda z=z,\quad \nabla(T_\lambda z)=\nabla z\quad\text{a.e. on }S_\lambda,
 \qquad \|\nabla(T_\lambda z)\|_\infty\leq C_{m,n}\lambda.
\end{equation}

We recall the argument of \cite[proof of Lemma~4.13]{Rindler2018} on the torus. Let $x,y$ be Lebesgue points of $z$ in $S_\lambda$ and put $r=d_{\T}(x,y)>0$. If $r<1/8$, all balls of radius at most $2r$ lift isometrically to $\R^n$. Writing $z_B$ for the mean on $B$, Poincar\'e's inequality on the balls $B_{2^{-i}r}(x)$ bounds the difference of successive means by $C2^{-i}r\lambda$. Summation gives $|z(x)-z_{B_r(x)}|\leq Cr\lambda$, and likewise at $y$. Both radius-$r$ balls lie in $B_{2r}(x)$, so comparison with its mean by Poincar\'e gives $|z(x)-z(y)|\leq Cr\lambda$. For $r\geq1/8$ this follows from $|z(x)|,|z(y)|\leq\lambda$. Extend the values at these Lebesgue points componentwise by the McShane formula on $\T$, taking zero if there are no such points. Locality of weak derivatives gives the gradient identity in \eqref{eq:truncation}.

\begin{lemma}[Approximation with bounded gradients]\label{lem:replacement}
Fix $\xi\in\R^{m\times n}$. Let $f_k\in\mathcal F(\alpha,p,Q)$ be extended $Q$-periodically, let $j_k\in\N$ and let $U_k(y)=\xi y+\Phi_k(y)$ with $\Phi_k\in W^{1,p}_{\per}(j_kQ;\R^m)$. Suppose that
\begin{equation}\label{eq:gradbound}
 \sup_k\fint_{j_kQ}|\nabla U_k|^p\,dy\leq B<\infty.
\end{equation}
For every $\varepsilon>0$ there is $M_\varepsilon<\infty$ depending only on $m,n,\alpha,p,|\xi|,B$ and $\varepsilon$ such that for every $k$ there is a $\xi$-affine-periodic map $\widehat U_k\in W^{1,\infty}(j_kQ;\R^m)$ satisfying
\begin{equation}\label{eq:replacementresult}
 \|\nabla\widehat U_k\|_\infty\leq M_\varepsilon,\qquad
 \fint_{j_kQ} f_k(y,\nabla\widehat U_k)\,dy
 \leq \fint_{j_kQ} f_k(y,\nabla U_k)\,dy+\varepsilon.
\end{equation}
\end{lemma}

\begin{proof}
Set $\varphi_k(x)=j_k^{-1}\Phi_k(j_kx)$ and subtract its mean on $\T$. Since $\xi+\nabla\varphi_k(x)=\nabla U_k(j_kx)$, \eqref{eq:gradbound}, periodic Poincar\'e and \eqref{eq:maximal} give
\[
 g_k:=\M(|\varphi_k|+|\nabla\varphi_k|),\qquad
 \int_{\T}g_k^p\,dx\leq C_{m,n,p}(B+|\xi|^p).
\]
We select the truncation level by a dyadic averaging argument, as in
\cite[proof of Theorem~2.5, equations~(2.24)--(2.27)]{DMS2008}.
For any $H\in\N$, summing a geometric series at each point gives
\[
 \sum_{h=1}^H 2^{hp}|\{g_k>2^h\}|
 \leq \frac{1}{1-2^{-p}}\int_{\T}g_k^p\,dx\leq C.
\]
Thus for each $k$ some $\lambda_k\in\{2,2^2,\ldots,2^H\}$ satisfies $\lambda_k^p|D_k|\leq C/H$, where $D_k=\{g_k>\lambda_k\}$. Put $\psi_k=T_{\lambda_k}\varphi_k$ and $\widehat U_k(y)=\xi y+j_k\psi_k(y/j_k)$. By \eqref{eq:truncation} the gradients in the rescaled energies agree off $D_k$. Nonnegativity and \eqref{eq:growth} therefore give
\[
 \fint_{j_kQ}\!\bigl[f_k(y,\nabla\widehat U_k)-f_k(y,\nabla U_k)\bigr]\,dy
 \leq \int_{D_k} f_k(j_kx,\xi+\nabla\psi_k)\,dx
 \leq C(1+|\xi|^p+\lambda_k^p)|D_k|\leq C/H.
\]
Choose $H$ so that $C/H\leq\varepsilon$. Then \eqref{eq:replacementresult} holds with $M_\varepsilon=|\xi|+C_{m,n}2^H$ for all periods $j_k$.
\end{proof}

\section{Uniform comparison on a class of Lipschitz maps}\label{sec:comparison}

The number of unit tiles in a nearly optimal multicell may grow without bound. The following compactness observation allows one to use a single $\Gamma$-liminf error on all of them.

\begin{lemma}[Uniform comparison for bounded Lipschitz maps]\label{lem:epiliminf}
Fix $M<\infty$ and $x_0\in Q$. Let
\[
 K_M=\{u\in W^{1,\infty}(Q;\R^m):u(x_0)=0,\ \operatorname{Lip}(u)\leq M\},
\]
with the Lipschitz representative on $\overline Q$. Suppose $F_k\geq0$, $F_k\xrightarrow{\Gamma}F$ weakly in $W^{1,p}(Q)$ and $F$ is finite on $K_M$. Then there exists $\eta_k=\eta_k(M)\downarrow0$ such that, for every $u\in K_M$, one can choose $v\in K_M$ with
\begin{equation}\label{eq:epi}
 \|v-u\|_{L^\infty(Q)}\leq\eta_k,
 \qquad F(v)\leq F_k(u)+\eta_k.
\end{equation}
\end{lemma}

\begin{proof}
$K_M$ is compact in $C^0(\overline Q)$ by Arzel\`a--Ascoli. Uniform convergence within this set entails weak $W^{1,p}$ convergence: gradients are bounded in $L^\infty$, and every weak cluster point has the distributional gradient of the uniform limit.

Fix $\rho>0$. Suppose that for infinitely many indices $k$ there is $u_k\in K_M$ for which no $v\in K_M$ within $\rho$ in sup norm satisfies $F(v)\leq F_k(u_k)+\rho$. After extracting, $u_k\to u\in K_M$ uniformly and hence weakly in $W^{1,p}$. For large $k$, $u$ itself is within $\rho$ of $u_k$, so $F(u)>F_k(u_k)+\rho$. Taking a limsup on the right contradicts $F(u)\leq\liminf_k F_k(u_k)$. Thus the assertion holds for each fixed $\rho$ and all sufficiently large $k$. Apply it successively to $\rho=1,1/2,1/3,\ldots$ and choose a slowly decreasing piecewise-constant $\eta_k$ to obtain \eqref{eq:epi}. For the finitely many initial indices take $v=0$ and $\eta_k=\max\{1,M\sqrt n,F(0)\}$.
\end{proof}

In Theorem~\ref{thm:main} upper growth gives finiteness on $K_M$.
Anchoring at $x_0$ leaves both energies unchanged.

\section{Continuity of the homogenized integrands}\label{sec:continuity}

\subsection{The lower bound}

\begin{proposition}\label{prop:lower}
Under the assumptions of Theorem~\ref{thm:main},
\[
 f_{\rm hom}(\xi)\leq\liminf_{k\to\infty}(f_k)_{\rm hom}(\xi)
 \qquad\text{for each }\xi\in\R^{m\times n}.
\]
\end{proposition}

\begin{proof}
Select a subsequence, still indexed by $k$, such that
\[
 (f_k)_{\rm hom}(\xi)\longrightarrow h
 :=\liminf_{k\to\infty}(f_k)_{\rm hom}(\xi).
\]
The values are uniformly finite because $c_1(f_k,\xi)\leq C(1+|\xi|^p)$. For each $k$ choose an integer $j_k$ and a $\xi$-affine-periodic $U_k$ on $j_kQ$ such that
\begin{equation}\label{eq:nearlymin}
 \frac1{j_k^n}\int_{j_kQ}f_k(y,\nabla U_k)\,dy
 \leq (f_k)_{\rm hom}(\xi)+\frac1k.
\end{equation}
By coercivity, \eqref{eq:gradbound} holds with a bound depending only
on the growth data and $\xi$. Fix $\varepsilon>0$.
Lemma~\ref{lem:replacement} gives, for every $k$, a $\xi$-affine-periodic
map $\widehat U_k$ with $|\nabla\widehat U_k|\leq M_\varepsilon$ and
\[
 \fint_{j_kQ}f_k(y,\nabla\widehat U_k)\,dy
 \leq (f_k)_{\rm hom}(\xi)+1/k+\varepsilon .
\]

Fix $x_0\in Q$ as in Lemma~\ref{lem:epiliminf} and write the integer tiles as $a+Q$, $a\in\{0,\ldots,j_k-1\}^n$. Define
\[
 u_{k,a}(x)=\widehat U_k(a+x)-\widehat U_k(a+x_0),
 \qquad x\in Q.
\]
Each $u_{k,a}\in K_{M_\varepsilon}$ has $F_k$-energy equal by periodicity
to the $f_k$-energy of $\widehat U_k$ on $a+Q$.
Lemma~\ref{lem:epiliminf} gives $v_{k,a}\in K_{M_\varepsilon}$ and a common
$\eta_k\to0$ such that
\begin{equation}\label{eq:tileepi}
 \|v_{k,a}-u_{k,a}\|_\infty\leq\eta_k,
 \qquad F(v_{k,a})\leq F_k(u_{k,a})+\eta_k.
\end{equation}

The comparison maps are joined to the original map in the collars shown in Figure~\ref{fig:tile-gluing}. For $0<\delta<1/8$, choose $\theta_\delta\in W^{1,\infty}(Q;[0,1])$ which vanishes where $\dist(x,\partial Q)<\delta$, equals one where $\dist(x,\partial Q)>2\delta$, and has $|\nabla \theta_\delta|\leq C_{m,n}/\delta$. On $a+Q$ set
\begin{equation}\label{eq:tileglue}
 \widetilde U_k(a+x)=\widehat U_k(a+x)
 +\theta_\delta(x)\bigl(v_{k,a}(x)-u_{k,a}(x)\bigr).
\end{equation}
These maps agree with $\widehat U_k$ near every tile face and therefore glue in $W^{1,p}$. On the outer faces they inherit its $\xi$-affine periodicity. Away from the width-$2\delta$ boundary collar, $\nabla \widetilde U_k=\nabla v_{k,a}$. In the collar,
\[
 |\nabla \widetilde U_k|\leq C_{m,n}\bigl(M_\varepsilon+\eta_k/\delta\bigr).
\]
Since $f\geq0$, its uniform upper $p$-growth and \eqref{eq:tileepi} yield on each tile
\begin{align}\label{eq:tilebound}
 \int_{a+Q}f(y,\nabla \widetilde U_k)\,dy
 &\leq F(v_{k,a})
       +C_{M_\varepsilon}\delta
       +C\delta(\eta_k/\delta)^p\notag\\
 &\leq F_k(u_{k,a})+\eta_k
       +C_{M_\varepsilon}\delta
       +C\delta(\eta_k/\delta)^p.
\end{align}
The periodicity of $f$ is used in identifying the translated tile's target energy with $F(v_{k,a})$. Sum \eqref{eq:tilebound} over precisely $j_k^n$ tiles and divide by $j_k^n$. As $\widetilde U_k$ is admissible for $c_{j_k}(f,\xi)$,
\begin{equation}\label{eq:lowerfinal}
 f_{\rm hom}(\xi)
 \leq h+\varepsilon+o(1)+\eta_k
       +C_{M_\varepsilon}\delta
       +C\delta(\eta_k/\delta)^p.
\end{equation}
With $M_\varepsilon$ fixed, let $k\to\infty$ and then $\delta\downarrow0$.
Finally let $\varepsilon\downarrow0$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,
    line cap=round,line join=round,every node/.style={text=ink}]
  \foreach \x in {0,3.8}{
    \begin{scope}[xshift=\x cm]
      \fill[black!14] (0,0) rectangle (3.8,3.8);
      \fill[white] (.40,.40) rectangle (3.40,3.40);
      \path[pattern=north east lines,pattern color=black!65]
          (.40,.40) rectangle (3.40,3.40);
      \fill[white] (.80,.80) rectangle (3.00,3.00);
      \draw[slate,thin] (.40,.40) rectangle (3.40,3.40);
      \draw[slate,thin] (.80,.80) rectangle (3.00,3.00);
    \end{scope}
  }
  \draw[ink,semithick] (0,0) rectangle (7.60,3.80);
  \draw[ink,thick] (3.80,0)--(3.80,3.80);
  \node[align=center] at (1.90,1.90)
    {$\nabla\widetilde U_k$\\[2pt]$=\nabla v_{k,a}$};
  \node[align=center] at (5.70,1.90)
    {$\nabla\widetilde U_k$\\[2pt]$=\nabla v_{k,a+e_i}$};
  \node[anchor=south] at (3.80,4.22)
    {$\widetilde U_k=\widehat U_k$ near the common face};
  \draw[->,ink] (3.80,4.21)--(3.80,3.84);

  \foreach \x/\y in {7.4/2.95,7.0/2.10,6.65/1.12}{
    \fill[ink] (\x,\y) circle (1.25pt);
    \draw[ink,thin] (\x,\y)--(8.08,\y);
  }
  \node[anchor=west] at (8.14,2.95) {$\theta_\delta=0$};
  \node[anchor=west] at (8.14,2.10)
    {$0\leq\theta_\delta\leq1,\quad |\nabla\theta_\delta|\leq C_{m,n}/\delta$};
  \node[anchor=west] at (8.14,1.12) {$\theta_\delta=1$};
  \draw[slate,thin] (0,-.18)--(.80,-.18);
  \foreach \x in {0,.40,.80}
    \draw[slate,thin] (\x,-.12)--(\x,-.24);
  \node[anchor=north,inner sep=1pt] at (.20,-.26) {$\delta$};
  \node[anchor=north,inner sep=1pt] at (.60,-.26) {$\delta$};
  \node[anchor=north] at (1.90,-.16) {$a+Q$};
  \node[anchor=north] at (5.70,-.16) {$a+e_i+Q$};
\end{tikzpicture}
\caption{The gluing in \eqref{eq:tileglue} on two adjacent unit tiles. On the gray band both maps agree with $\widehat U_k$, so their traces match across the common face. The cutoff varies only in the hatched band. In each white interior the gradient agrees with that of the corresponding comparison map.}
\label{fig:tile-gluing}
\end{figure}

\subsection{Boundary modification and the upper bound}

The upper bound uses only a \emph{fixed} supercell. The boundary modification below is the standard recovery-sequence construction of \cite[Proposition~11.7]{BD1998}, recalled in \cite[Remark~2.2(vi)]{BB2009}. We give the proof to specify how the width of the boundary layer is chosen.

\begin{lemma}[Fixed-tile boundary modification]\label{lem:boundary}
Let $u\in W^{1,p}(Q;\R^m)$, and let $w_k\rightharpoonup u$ in $W^{1,p}(Q)$ be a recovery sequence with $\limsup_k F_k(w_k)\leq F(u)$. For every $\sigma>0$ there are $\widetilde w_k\in W^{1,p}(Q;\R^m)$ with $\widetilde w_k\rightharpoonup u$ in $W^{1,p}(Q;\R^m)$, agreeing with $u$ in a neighborhood of $\partial Q$, such that
\[
 \limsup_{k\to\infty} F_k(\widetilde w_k)\leq F(u)+\sigma.
\]
The neighborhood may depend on $\sigma$ but not on $k$.
\end{lemma}

\begin{proof}
Weak $W^{1,p}$ convergence and compact embedding imply $w_k\to u$ strongly in $L^p(Q)$. For all sufficiently large $k$ we have $F_k(w_k)\leq F(u)+1$.
By coercivity,
\[
 \int_Q(1+|\nabla w_k|^p)\,dx
 \leq 1+\frac{F(u)+1+\alpha_2}{\alpha_1}=:C_u .
\]
This bound is independent of the collar width and of the number of shells.
For the finitely many earlier indices take $\widetilde w_k=u$.
 For $\rho>0$ let $C_\rho=\{x\in Q:\dist(x,\partial Q)<\rho\}$. Choose $\rho$ sufficiently small that
\begin{equation}\label{eq:collaru}
 \int_{C_\rho}(1+|\nabla u|^p)\,dx
\end{equation}
is as small as needed. Divide the inner half $C_\rho\setminus C_{\rho/2}$ into $N$ shells according to the distance to $\partial Q$. For every sufficiently large $k$, one of these shells, say $S_{k}$, satisfies
\begin{equation}\label{eq:shell}
 \int_{S_k}(1+|\nabla w_k|^p)\,dx
 \leq\frac1N\int_{C_\rho}(1+|\nabla w_k|^p)\,dx
 \leq\frac{C_u}{N}.
\end{equation}
If $S_k=\{a_k<\dist(x,\partial Q)<b_k\}$, choose a Lipschitz cutoff $\tau_k$ which equals zero for $\dist(x,\partial Q)\leq a_k$, equals one for $\dist(x,\partial Q)\geq b_k$, and satisfies $|\nabla \tau_k|\leq C N/\rho$. Since $a_k\geq\rho/2$, this leaves a fixed neighborhood of $\partial Q$ unchanged. Put
\[
 \widetilde w_k=u+\tau_k(w_k-u).
\]
It equals $u$ near $\partial Q$ and $w_k$ beyond $C_\rho$. On the transition shell its gradient is bounded by
\[
 |\nabla \widetilde w_k|\leq |\nabla u|+|\nabla w_k|+\frac{CN}{\rho}|w_k-u|.
\]
For fixed $\rho$ and $N$, the construction and this estimate give
\[
 \|\widetilde w_k-u\|_{L^p(Q)}
 \leq\|w_k-u\|_{L^p(Q)}\longrightarrow0,
 \qquad
 \sup_k\|\nabla\widetilde w_k\|_{L^p(Q)}<\infty.
\]
Hence $\widetilde w_k\rightharpoonup u$ in $W^{1,p}(Q;\R^m)$.
Because $f_k\geq0$, its upper growth bound, \eqref{eq:shell}, and the strong $L^p$ convergence give
\[
 \limsup_k F_k(\widetilde w_k)
 \leq F(u)
  +C\int_{C_\rho}(1+|\nabla u|^p)\,dx
  +C\frac{C_u}{N}.
\]
Here $N$ and $\rho$ are fixed before $k\to\infty$, so the cutoff term $(N/\rho)^p\|w_k-u\|_p^p$ vanishes. First make \eqref{eq:collaru} small by choosing $\rho$, then choose $N$ large, and obtain the prescribed $\sigma$.
\end{proof}

\begin{proposition}[Fixed-supercell convergence]\label{prop:fixed}
Under the hypotheses of Theorem~\ref{thm:main}, for each fixed $j\in\mathbb N$ and $\xi\in\R^{m\times n}$,
\[
 c_j(f_k,\xi)\longrightarrow c_j(f,\xi).
\]
\end{proposition}

\begin{proof}
For the upper bound, fix $\sigma>0$ and a $\xi$-affine-periodic $U$ on $jQ$ with normalized $f$-energy at most $c_j(f,\xi)+\sigma$. There are only $j^n$ unit tiles. On each tile, translate the restriction of $U$ to $Q$, take a $\Gamma$-recovery sequence, and apply Lemma~\ref{lem:boundary} with error $\sigma$ per tile. All modified maps agree with $U$ near tile faces, so they glue to a $\xi$-affine-periodic competitor on $jQ$. Exact unit periodicity identifies the energies of the translated tile problems with $F_k$ and $F$. After division by $j^n$, the total modification error is at most $\sigma$. Therefore
\[
 \limsup_k c_j(f_k,\xi)\leq c_j(f,\xi)+2\sigma.
\]
Let $\sigma\downarrow0$.

For the lower bound, first pass to a subsequence realizing $\liminf_k c_j(f_k,\xi)$. Take almost minimizers $U_k=\xi x+\Phi_k$ on this \emph{fixed} $jQ$, normalize the mean of $\Phi_k$, and use coercivity and periodic Poincar\'e to extract $U_k\rightharpoonup U$ in $W^{1,p}(jQ)$. The affine-periodic trace condition is weakly closed. On each of the finitely many translated unit tiles, the $\Gamma$-liminf inequality applies to the pulled-back restrictions. Summing the finitely many inequalities gives
\[
 c_j(f,\xi)
 \leq \frac1{j^n}\int_{jQ}f(x,\nabla U)\,dx
 \leq\liminf_k c_j(f_k,\xi).
\]
This completes the proof.
\end{proof}

For $j=1$ and a homogeneous limit, convergence of cell values follows by the argument of \cite[(5.2) and Remark~5.3]{BB2009}, which also applies to nonconvex constituents. Proposition~\ref{prop:lower} is the additional step needed to pass through the infimum over all $j$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:lower} proves the lower bound for $(f_k)_{\rm hom}(\xi)$. For every fixed $j$, Proposition~\ref{prop:fixed} gives
\[
 \limsup_k (f_k)_{\rm hom}(\xi)
 \leq\lim_{k\to\infty}c_j(f_k,\xi)=c_j(f,\xi).
\]
Take the infimum in $j$. The fixed-supercell assertion is Proposition~\ref{prop:fixed}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:homogeneous}]
It remains only to identify $(W^*)_{\rm hom}$. Fix $\varphi\in W^{1,p}_{\per}(jQ;\R^m)$ and extend it periodically. The maps $u_\ell(x)=\xi x+(j\ell)^{-1}\varphi(j\ell x)$ converge weakly to $x\mapsto\xi x$ in $W^{1,p}(Q;\R^m)$. Exact tiling gives their $W^*$-energy as $j^{-n}\int_{jQ}W^*(\xi+\nabla\varphi)$. By the metric formulation on $Q$ in Section~\ref{sec:notation}, the limit functional is sequentially weakly lower semicontinuous. Hence
\[
 W^*(\xi)\leq\frac1{j^n}\int_{jQ}W^*(\xi+\nabla \varphi).
\]
The constant competitor gives the opposite bound. Thus $c_j(W^*,\xi)=(W^*)_{\rm hom}(\xi)=W^*(\xi)$, and Theorem~\ref{thm:main} applies.
\end{proof}

\section{Local \texorpdfstring{$G$}{G}-closure without convexity}\label{sec:gclosure}

Fix $N\geq1$ constituents $W^{(1)},\ldots,W^{(N)}\in\mathcal{F}(\alpha,p)$. Set
\[
 \mathcal X(\Omega):=\Bigl\{\chi=(\chi^{(1)},\ldots,\chi^{(N)})
 \in L^\infty(\Omega;\{0,1\}^N):\sum_{i=1}^N\chi^{(i)}=1
 \text{ a.e.}\Bigr\},
\]
and, for $\chi\in\mathcal X(\Omega)$,
\[
 W_\chi(x,\xi)=\sum_{i=1}^N\chi^{(i)}(x)W^{(i)}(\xi),
 \qquad F_\chi(u;A)=\int_A W_\chi(x,\nabla u(x))\,dx,
 \quad A\in\mathcal O(\Omega).
\]
We say that $W^*\in\mathcal F(\alpha,p,\Omega)$ is the \emph{effective energy density} of $\{\chi_k\}$ if
\begin{equation}\label{eq:effective-local}
 F_{\chi_k}(\cdot;A)\xrightarrow{\Gamma}F^*(\cdot;A),
 \qquad F^*(u;A):=\int_AW^*(x,\nabla u)\,dx,
 \quad\text{for every }A\in\mathcal O(\Omega).
\end{equation}
Here $\Gamma$-convergence is taken in weak $W^{1,p}(A;\R^m)$, and
\eqref{eq:effective-local} holds along the same sequence for all $A$,
including $\Omega$. Testing on open sets with affine maps and using
continuity in $\xi$ determines the density up to a single null set in $x$,
independent of $\xi$.

\medskip
\noindent\textbf{The choice of representative.}
Definition~3.1 of \cite{BB2009} specifies the $\Gamma$-limit on $\Omega$.
The restriction assertion in \cite[Remark~2.2(iii)]{BB2009} requires
a qualification. An arbitrary density representing that functional on
$\Omega$ need not represent the limits on its open subsets. For the
restriction and blow-up arguments of \cite[Lemma~3.4 and Theorem~3.5]{BB2009}
we therefore require \eqref{eq:effective-local}. The relation between the
two definitions for homogeneous densities on $Q$ is given in
Corollary~\ref{cor:homogeneous-realization} below.

For example, take $W^{(1)}(\xi)=|\xi|^p$, $W^{(2)}(\xi)=|\xi|^p+1$
and choose partitions on $Q$ such that
$\chi_k^{(2)}\overset{*}{\rightharpoonup}x_1$.
One can take $\chi_k^{(2)}(x)=\mathbf1_{\{\langle kx_1\rangle<x_1\}}$:
on each interval $(r/k,(r+1)/k)$ the fraction of the interval selected
lies between $r/k$ and $(r+1)/k$. For every open $A\subseteq Q$,
the phase contribution tends to $\int_A x_1\,dx$, and weak lower
semicontinuity and constant recovery give the localized density
$|\xi|^p+x_1$. On $Q$ the same functional is represented by
$|\xi|^p+1/2$. On $A=(0,1/2)\times(0,1)^{n-1}$ the two additive
contributions are $1/8$ and $1/4$, respectively.
Moreover, for fractions $(1-t,t)$ every periodic mixture of these
constituents has homogenized density $|\xi|^p+t$ by Jensen's inequality.
Thus only the localized representative in this example satisfies
the pointwise condition for the prescribed fractions.

For a constant fraction vector $\theta\in[0,1]^N$ with $\sum_i\theta^{(i)}=1$, let $\mathcal G_\theta(\Omega)$ be the set of all $W^*\in\mathcal{F}(\alpha,p)$ for which there are $\chi_k\in\mathcal X(\Omega)$ satisfying $\chi_k\stackrel{*}{\rightharpoonup}\theta$ in $L^\infty$ and
\begin{equation}\label{eq:gclosure-Gamma}
 F_{\chi_k}(\cdot;A)
 \xrightarrow{\Gamma}\left[u\mapsto\int_A W^*(\nabla u)\,dx\right]
 \quad\text{for every }A\in\mathcal O(\Omega).
\end{equation}
This set is independent of the nonempty bounded open set $\Omega$. To see this, let $\Omega'$ be another such set, choose $a,\rho$ with $\rho>0$ and $a+\rho\overline{\Omega'}\subset\Omega$, and set $\widetilde\chi_k(y)=\chi_k(a+\rho y)$. The weak-star limit remains $\theta$. For every $A\in\mathcal O(\Omega')$, the change of variables $x=a+\rho y$ and $v(a+\rho y)=\rho u(y)$ is a weak-$W^{1,p}$ homeomorphism, preserves gradients, and multiplies the energies by $\rho^n$. Applying \eqref{eq:gclosure-Gamma} on $a+\rho A$ gives the required limit on $A$. Interchanging the domains proves equality of the classes. This is the argument of \cite[Lemma~3.4]{BB2009}, with its localization hypothesis explicit. Write the class as $\mathcal G_\theta$.

For $\chi\in\mathcal X(Q)$, extend $\chi$ $Q$-periodically and denote by $(W_\chi)_{\rm hom}$ its multicell homogenized density. Define
\begin{align}
 P_\theta&:=\Bigl\{(W_\chi)_{\rm hom}:\chi\in\mathcal X(Q),
                   \int_Q\chi(x)\,dx=\theta\Bigr\},\label{eq:gclosure-P}\\
 G_\theta&:=\Bigl\{W\in\mathcal{F}(\alpha,p):\text{there are }W_k\in P_\theta
                  \text{ with }W_k(\xi)\to W(\xi)
                  \text{ for every }\xi\in\R^{m\times n}\Bigr\}.
                  \label{eq:gclosure-G}
\end{align}
As $|Q|=1$, the integral in \eqref{eq:gclosure-P} is the vector of volume fractions. The notation follows \cite[Sections~3 and~5]{BB2009}, with effective densities understood throughout in the localized sense \eqref{eq:effective-local}. Periodic homogenization on every open set gives $P_\theta\subset\mathcal G_\theta$, and $P_\theta$ can be strictly contained in $G_\theta$ \cite[Example~5.2]{BB2009}.

Every density in $G_\theta$ is quasiconvex. Indeed, periodic homogenization makes each $W_k\in P_\theta$ quasiconvex. If $W_k\to W$ pointwise with $W\in G_\theta$, then for every $\xi\in\R^{m\times n}$ and $\varphi\in W^{1,\infty}_0(Q;\R^m)$,
\[
 W(\xi)=\lim_{k\to\infty}W_k(\xi)
 \leq\lim_{k\to\infty}\int_Q W_k(\xi+\nabla\varphi)\,dx
 =\int_Q W(\xi+\nabla\varphi)\,dx.
\]
The last equality follows from dominated convergence and the common upper $p$-growth bound. This proves quasiconvexity and justifies its use for members of $G_\theta$ in the stability and localization arguments below.

We use the exact-fraction construction of \cite[Lemma~3.2]{BB2009}
after periodization. The truncation in Lemma~\ref{lem:replacement}
controls the resulting change in energy uniformly in the period.

\begin{lemma}[Stability under changes of phase]\label{lem:phase-stability}
Fix $\xi\in\R^{m\times n}$ and $0<\varepsilon\leq1$. There is
$M_\varepsilon$ depending only on $m,n,\alpha,p,|\xi|$ and $\varepsilon$
such that for $\chi,\widetilde\chi\in\mathcal X(Q)$ and
$E=\{\chi\ne\widetilde\chi\}\subset Q$,
\begin{equation}\label{eq:gclosure-stability}
 \sup_{j\in\N}
 \big|c_j(W_\chi,\xi)-c_j(W_{\widetilde\chi},\xi)\big|
 \leq\varepsilon+\alpha_3(1+M_\varepsilon^p)|E|.
\end{equation}
The same bound holds for
$|(W_\chi)_{\rm hom}(\xi)-(W_{\widetilde\chi})_{\rm hom}(\xi)|$.
\end{lemma}

\begin{proof}
Fix $j$ and choose a $\xi$-affine-periodic competitor on $jQ$ with
mean $W_\chi$-energy at most $c_j(W_\chi,\xi)+\varepsilon/2$.
The affine test map and coercivity bound the mean $p$-th power of its
gradient by $(\alpha_3(1+|\xi|^p)+1+\alpha_2)/\alpha_1$.
Lemma~\ref{lem:replacement} with tolerance $\varepsilon/2$ gives a
competitor $U$ with $\|\nabla U\|_\infty\leq M_\varepsilon$ and mean
energy at most $c_j(W_\chi,\xi)+\varepsilon$.
The periodic copies of $E$ occupy a fraction $|E|$ of $jQ$.
By nonnegativity and the upper growth bound,
\[
 c_j(W_{\widetilde\chi},\xi)
 \leq \fint_{jQ} W_{\widetilde\chi}(x,\nabla U)\,dx
 \leq c_j(W_\chi,\xi)+\varepsilon+\alpha_3(1+M_\varepsilon^p)|E|.
\]
Interchanging the partitions gives \eqref{eq:gclosure-stability}.
Taking the infimum in $j$ in each of the two one-sided inequalities
proves the assertion for the homogenized densities.
\end{proof}

We recall and slightly restate our main result.
\begin{restate}
For the fixed constituents $W^{(1)},\ldots,W^{(N)}\in\mathcal{F}(\alpha,p)$,
\begin{equation}\label{eq:gclosure-equality}
 \mathcal G_\theta=G_\theta
 \qquad\text{for every constant fraction vector }\theta\in[0,1]^N,
 \quad\sum_i\theta^{(i)}=1.
\end{equation}
Consequently, if $\Omega\subset\R^n$ is nonempty, bounded and open, $\theta\in L^\infty(\Omega;[0,1]^N)$ with $\sum_i\theta^{(i)}=1$ almost everywhere, and $W^*\in\mathcal{F}(\alpha,p,\Omega)$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item There are $\chi_k\in\mathcal X(\Omega)$ with $\chi_k\stackrel{*}{\rightharpoonup}\theta$ and
\[
 F_{\chi_k}(\cdot;A)\xrightarrow{\Gamma}
 \left[u\mapsto\int_A W^*(x,\nabla u)\,dx\right]
 \quad\text{for every }A\in\mathcal O(\Omega).
\]
\item $W^*(x,\cdot)\in G_{\theta(x)}$ for almost every $x\in\Omega$.
\end{enumerate}
\end{restate}

We isolate the diagonal argument used in the proof. A rational cube
is an axis-parallel cube with rational vertices.

\begin{lemma}[Simultaneous diagonalization]\label{lem:diagonal}
Let $\Omega$ be bounded and open and let $\mathcal C$ be a nonempty
countable family of open cubes in $\Omega$. In particular, we allow
$\Omega=Q$ and $\mathcal C=\{Q\}$. Suppose that
$\chi_{\ell,j}\in\mathcal X(\Omega)$ and that
\[
 \chi_{\ell,j}\overset{*}{\rightharpoonup}\theta_\ell
 \overset{*}{\rightharpoonup}\theta
 \quad\text{in }L^\infty(\Omega;\R^N),
 \qquad
 F_{\chi_{\ell,j}}(\cdot;C)\xrightarrow{\Gamma}I_\ell^C
 \xrightarrow{\Gamma}I^C
 \quad(C\in\mathcal C),
\]
where the first limits are taken as $j\to\infty$ for fixed $\ell$ and the
second as $\ell\to\infty$. Let $I_\ell^C,I^C$ be gradient integrals with
densities in $\mathcal F(\alpha,p,C)$. There are strictly increasing
integers $j(\ell)$ such that $\chi_\ell:=\chi_{\ell,j(\ell)}$
converges weak-star to $\theta$ and
$F_{\chi_\ell}(\cdot;C)\xrightarrow{\Gamma}I^C$ for every $C\in\mathcal C$.
If $\mathcal C$ contains every rational cube compactly contained in
$\Omega$ and $I^C=F^*(\cdot;C)$ for a common density
$W^*\in\mathcal F(\alpha,p,\Omega)$, then \eqref{eq:effective-local}
holds for $\chi_\ell$.
\end{lemma}

\begin{proof}
On each $C$ use strong $L^p$ convergence, extending the functionals by
$+\infty$ off $W^{1,p}$ as in Section~\ref{sec:notation}. We may work on
$X_C:=\{u\in L^p(C;\R^m):\int_C u\,dx=0\}$. Subtracting the mean is
continuous and preserves every energy, so it gives the restricted
recovery sequences. Conversely, subtract the means in the liminf
inequality and add the limit map's mean to the restricted recovery sequences.

Replacing each term $H_k$ of a sequence on $X_C$ by its lower
semicontinuous envelope $\overline H_k$ preserves $\Gamma$-limits.
Indeed, $\overline H_k\leq H_k$ and, whenever $\overline H_k(u_k)<\infty$,
there is $v_k$ with $\|v_k-u_k\|_p<1/k$ and
$H_k(v_k)\leq\overline H_k(u_k)+1/k$. The limits $I_\ell^C,I^C$ are
already lower semicontinuous. All these functionals share the lower
semicontinuous minorant $\alpha_1\|\nabla u\|_p^p-\alpha_2|C|$, extended
by $+\infty$ off $W^{1,p}$, whose sublevels are compact in $X_C$ by
Poincar\'e's inequality and Rellich compactness.

For a lower semicontinuous functional $H$ in this equicoercive family set
\[
 T_q H(v):=\inf_{u\in X_C}\{H(u)+q\|u-v\|_p\},\qquad q\in\N.
\]
On this family $\Gamma$-convergence is metrizable
\cite[Theorem~10.22]{DalMaso1993}. For our metric $d_C$ we use the product
metric on the values $T_qH(v)$ for all $q\in\N$ and $v$ in a countable
dense subset of $X_C$. Indeed, if $H_k\xrightarrow{\Gamma}H$
in this family, equicoercivity gives convergence of the perturbed minima.
Conversely, convergence of these values extends to every $v$ by the common
Lipschitz bound $q$. For $v_k\to v$ we have
$H_k(v_k)\geq T_q H_k(v_k)\to T_q H(v)$. Now $T_q H(v)\uparrow H(v)$ by
lower semicontinuity, giving the liminf inequality. If
$H(v)<\infty$, minimizers for $T_q H_k(v)$ with $q=q(k)\to\infty$ so
slowly that $|T_q H_k(v)-T_q H(v)|\to0$ converge to $v$ by nonnegativity
and give recovery.

Enumerate the cubes as $C_s$, repeating them if necessary, and take a
dense sequence $\varphi_s$ in $L^1(\Omega;\R^N)$. Set $j(0)=0$ and choose
$j(\ell)>j(\ell-1)$ so that for $s\leq\ell$,
\[
 d_{C_s}\bigl(\overline{F_{\chi_\ell}(\cdot;C_s)},I_\ell^{C_s}\bigr)
 +\left|\int_\Omega(\chi_\ell-\theta_\ell)\cdot\varphi_s\,dx\right|
 <1/\ell.
\]
The triangle inequality and the preceding equivalences give convergence
on each cube. Density and uniform boundedness give the weak-star limit.

Under the last hypotheses, every subsequence admits, by localized
compactness, a further subsequence with limit density $f$. Testing on rational cubes
with $u(x)=\xi x$ gives $\int_C f(x,\xi)\,dx=\int_C W^*(x,\xi)\,dx$.
Lebesgue differentiation for rational matrices and continuity in $\xi$
identify the densities for every $x$ outside a single null set in $\Omega$ and every $\xi$. The subsequence criterion
on smooth subdomains and the exhaustion argument of
Section~\ref{sec:notation} give \eqref{eq:effective-local}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gclosure}]
We first prove the class identity \eqref{eq:gclosure-equality}.
For the local equivalence we adapt the blow-up and reconstruction
arguments of \cite[Theorem~3.5]{BB2009}.

\medskip
\noindent\textbf{Step 1. Periodization of a homogeneous realization
($\mathcal G_\theta\subset G_\theta$).}
Let $W^*\in\mathcal G_\theta$. By domain independence it has a realizing
sequence $\chi_k\in\mathcal X(Q)$. Extend these partitions periodically.
Corollary~\ref{cor:homogeneous} applied to the original sequence gives
\[
 (W_{\chi_k})_{\rm hom}(\xi)\longrightarrow W^*(\xi)
 \qquad\text{for every }\xi\in\R^{m\times n}.
\]
Now put $\theta_k=\int_Q\chi_k\,dx$. Since $\theta_k\to\theta$,
we can correct the fractions by changing phases on a set of vanishing
measure. Indeed, remove the excess volume from each overrepresented
phase and distribute it among the remaining phases according to their
deficits. Nonatomicity of Lebesgue measure gives partitions
$\widetilde\chi_k\in\mathcal X(Q)$ satisfying
\begin{equation}\label{eq:gclosure-change-set}
 \int_Q\widetilde\chi_k\,dx=\theta,\qquad
 |\{\widetilde\chi_k\ne\chi_k\}|=
 \frac12\sum_{i=1}^N|\theta_k^{(i)}-\theta^{(i)}|\longrightarrow0.
\end{equation}
By Lemma~\ref{lem:phase-stability}, letting first $k\to\infty$ and then
$\varepsilon\downarrow0$, we obtain
\begin{equation}\label{eq:gclosure-commutation}
 (W_{\widetilde\chi_k})_{\rm hom}(\xi)
 \longrightarrow W^*(\xi)
 \qquad\text{for every }\xi\in\R^{m\times n}.
\end{equation}
Each density on the left belongs to $P_\theta$, hence $W^*\in G_\theta$.
This argument uses only the $\Gamma$-limit on $Q$ of the original sequence.

\medskip
\noindent\textbf{Step 2. Realization of a pointwise limit
($G_\theta\subset\mathcal G_\theta$).}
Let $V_\ell\in P_\theta$ converge pointwise to $V\in G_\theta$.
Choose $Q$-periodic partitions $\eta_\ell$ with
$\int_Q\eta_\ell\,dx=\theta$ and $V_\ell=(W_{\eta_\ell})_{\rm hom}$.
Set $\chi_{\ell,j}(x)=\eta_\ell(jx)$. For fixed $\ell$, these partitions
converge weak-star to $\theta$ as $j\to\infty$.
By periodic homogenization \cite[Theorem~2.5]{BB2009}, on every rational cube
$C\Subset Q$ we have
\[
 F_{\chi_{\ell,j}}(\cdot;C)\xrightarrow{\Gamma}
 \left[u\mapsto\int_C V_\ell(\nabla u)\,dx\right].
\]
The densities $V_\ell$ are quasiconvex and satisfy the common growth bounds.
By the pointwise stability result in Section~\ref{sec:notation}, the
functionals on the right $\Gamma$-converge as $\ell\to\infty$ to the
corresponding functional of $V$.
Lemma~\ref{lem:diagonal} now gives a single sequence realizing $V$ on every
open subset of $Q$ with weak-star fraction limit $\theta$. In fact, each
partition in the diagonal sequence has exact fractions, since $j(\ell)$
is an integer. This proves \eqref{eq:gclosure-equality}.

\medskip
\noindent\textbf{Step 3. Blow-up at a Lebesgue point
\textup{(i)}$\Rightarrow$\textup{(ii)}.}
Assume \textup{(i)}. The localized integral limit has quasiconvex
density $W^*(x,\cdot)$ for almost every $x$ by weak lower semicontinuity.
Fix a Lebesgue point $x_0$ of $\theta$ outside the exceptional set
of \cite[Lemma~2.3]{BB2009} for $W^*$ and the null set where the growth
or continuity hypotheses may fail. Take $\rho_\ell\downarrow0$ with
$x_0+\rho_\ell Q\Subset\Omega$ and put
\[
 \chi_{\ell,j}(y)=\chi_j(x_0+\rho_\ell y),\qquad
 \theta_\ell(y)=\theta(x_0+\rho_\ell y),\qquad
 f_\ell(y,\xi)=W^*(x_0+\rho_\ell y,\xi).
\]
For each $\ell$, a change of variables in \textup{(i)} gives
$\chi_{\ell,j}\overset{*}{\rightharpoonup}\theta_\ell$ and
\[
 F_{\chi_{\ell,j}}(\cdot;Q)\xrightarrow{\Gamma}
 \left[u\mapsto\int_Q f_\ell(y,\nabla u)\,dy\right]
 \quad\text{as }j\to\infty .
\]
The freezing lemma just cited gives the $\Gamma$-limit of the right-hand
side as $\ell\to\infty$, with density $W^*(x_0,\cdot)$.
Also $\theta_\ell\to\theta(x_0)$ in $L^1(Q)$ and weak-star in $L^\infty(Q)$
by uniform boundedness. Apply Lemma~\ref{lem:diagonal} with
$\mathcal C=\{Q\}$. The resulting whole-cube realization and the argument
of Step~1 give $W^*(x_0,\cdot)\in G_{\theta(x_0)}$.

\medskip
\noindent\textbf{Step 4. Reconstruction
\textup{(ii)}$\Rightarrow$\textup{(i)}.}
Assume \textup{(ii)}. By Lusin's and Scorza--Dragoni's theorems and
inner regularity, choose compact sets $K_\ell\Subset\Omega$ with
$|\Omega\setminus K_\ell|\to0$ on which \textup{(ii)} holds everywhere,
$\theta$ is continuous and $W^*$ is jointly continuous on
$K_\ell\times\{\xi:|\xi|\leq\ell\}$. Select the open cubes $B_{\ell,r}$
of a finite grid meeting $K_\ell$, and take
$x_{\ell,r}\in B_{\ell,r}\cap K_\ell$. Choose the mesh so small that their
closures lie in $\Omega$ and the oscillations of $\theta$ and
$W^*(\cdot,\xi)$ on each $B_{\ell,r}\cap K_\ell$ are at most $1/\ell$,
uniformly for $|\xi|\leq\ell$. Grid faces have zero measure.

Write $U_\ell=\bigcup_r B_{\ell,r}$ and denote by $\mathcal Q W^{(1)}$
the quasiconvex envelope of the first constituent. Put
\[
 \theta_\ell(x)=
 \begin{cases}
 \theta(x_{\ell,r}),&x\in B_{\ell,r},\\
 (1,0,\ldots,0),&x\notin U_\ell,
 \end{cases}
 \qquad
 V_\ell(x,\xi)=
 \begin{cases}
 W^*(x_{\ell,r},\xi),&x\in B_{\ell,r},\\
 \mathcal QW^{(1)}(\xi),&x\notin U_\ell.
 \end{cases}
\]
The densities $V_\ell$ are quasiconvex in the matrix variable and satisfy
the common growth bounds. The estimates on $K_\ell$ and upper growth
on its complement give
\begin{equation}\label{eq:local-approximation}
 \|\theta_\ell-\theta\|_{L^1(\Omega)}\to0,
 \qquad
 \int_\Omega\sup_{|\xi|\leq R}|V_\ell(x,\xi)-W^*(x,\xi)|\,dx\to0
 \quad(R<\infty).
\end{equation}
By a diagonal extraction over integer $R$, the convergence
$V_\ell(x,\cdot)\to W^*(x,\cdot)$ is locally uniform in the matrix
for every $x$ outside a single null set in $\Omega$.
The stability result in Section~\ref{sec:notation} gives convergence of
the corresponding integral functionals on every open subset, and
$\theta_\ell\overset{*}{\rightharpoonup}\theta$ in $L^\infty$.

For fixed $\ell$, \eqref{eq:gclosure-equality} and domain independence
supply a local realization on each $B_{\ell,r}$ with the indicated
constant fractions and density. Combine these finitely many sequences
into partitions $\chi_{\ell,j}$ and take the pure first phase on
$\Omega\setminus U_\ell$. Then
$\chi_{\ell,j}\overset{*}{\rightharpoonup}\theta_\ell$ as $j\to\infty$.
Every localized subsequential limit has density $V_\ell$ in the selected
cubes and in the interior of their complement, where relaxation gives
$\mathcal QW^{(1)}$. These regions cover $\Omega$ up to finitely many
cube faces. The localized subsequence criterion of Section~\ref{sec:notation}
therefore gives convergence for the full sequence in $j$.
Finally apply Lemma~\ref{lem:diagonal} to all rational cubes compactly
contained in $\Omega$. This yields \textup{(i)}.
\end{proof}

\begin{corollary}[Homogeneous realizations on the unit cube]\label{cor:homogeneous-realization}
Fix a constant fraction vector $\theta$ and $W^*\in\mathcal F(\alpha,p)$.
Then $W^*\in\mathcal G_\theta$ if and only if there are partitions
$\chi_k\in\mathcal X(Q)$ with $\chi_k\overset{*}{\rightharpoonup}\theta$
in $L^\infty(Q;\R^N)$ such that
\[
 F_{\chi_k}(\cdot;Q)\xrightarrow{\Gamma}
 \left[u\mapsto\int_Q W^*(\nabla u)\,dx\right].
\]
\end{corollary}
\begin{proof}
A localized realization gives the displayed convergence by taking $A=Q$.
Conversely, Corollary~\ref{cor:homogeneous} gives
$(W_{\chi_k})_{\rm hom}\to W^*$ pointwise. Correcting the fractions
as in \eqref{eq:gclosure-change-set} and applying
Lemma~\ref{lem:phase-stability} gives \eqref{eq:gclosure-commutation},
so $W^*\in G_\theta$. Step~2 of the proof of Theorem~\ref{thm:gclosure}
then gives a localized realization, possibly by a different sequence.
\end{proof}

\section{Uniform finite-supercell approximation}\label{sec:finite}

The infimum in \eqref{eq:hom} is a limit along the full sequence of integer periods.
With the normalization
\[
 b(\xi):=\max\{1,|\xi|^p\},
\]
the convergence is uniform both in the density and in the matrix.

\begin{corollary}[Uniform approximation by large supercells]\label{cor:uniform}
For every fixed choice of $\alpha,p,m,n$ with
$\mathcal F(\alpha,p,Q)\ne\varnothing$, we have
\begin{equation}\label{eq:uniformJ}
 \lim_{L\to\infty}
 \sup_{\substack{f\in\mathcal F(\alpha,p,Q)\\ \xi\in\R^{m\times n}}}
 \frac{c_L(f,\xi)-f_{\rm hom}(\xi)}{b(\xi)}=0.
\end{equation}
\end{corollary}

\begin{proof}
Given $f$ and $\xi$, put $t=b(\xi)^{1/p}$ and
$g(x,A)=t^{-p}f(x,\xi+tA)$. Since $t\geq1$ and $|\xi/t|\leq1$,
all these densities belong to $\mathcal F(\beta,p,Q)$ with
\[
 \beta=\bigl(2^{1-p}\alpha_1,\alpha_1+\alpha_2,(1+2^{p-1})\alpha_3\bigr).
\]
Multiplication of the periodic corrector by $t$ gives
\[
 c_j(g,0)=\frac{c_j(f,\xi)}{b(\xi)}
 \quad\text{for every }j\in\N,\qquad
 g_{\rm hom}(0)=\frac{f_{\rm hom}(\xi)}{b(\xi)}.
\]

Fix $\varepsilon>0$. We first claim that there exists $J\in\N$ such that
\begin{equation}\label{eq:finite-family}
 \min_{1\leq j\leq J}c_j(g,0)\leq g_{\rm hom}(0)+\varepsilon
 \qquad\text{for every }g\in\mathcal F(\beta,p,Q).
\end{equation}
Otherwise, for each $k$ choose $g_k$ violating \eqref{eq:finite-family} with $J=k$.
By integral $\Gamma$-compactness on $Q$ \cite[Theorem~12.5]{BD1998}, a subsequence
of the associated functionals $\Gamma$-converges to an integral functional with
a nonnegative Carath\'eodory density $h$ of uniform upper $p$-growth.
Extend $h$ periodically. For every fixed $j$, the inequality
$c_j(g_k,0)>(g_k)_{\rm hom}(0)+\varepsilon$ holds for $k\geq j$.
Passing to the limit along this subsequence by Theorem~\ref{thm:main} gives
$c_j(h,0)\geq h_{\rm hom}(0)+\varepsilon$ for every $j$, contradicting \eqref{eq:hom}.

For a given $g$ choose $j\leq J$ as in \eqref{eq:finite-family}.
Take a mean-zero $j$-periodic corrector $\varphi$ with mean energy at most
$c_j(g,0)+\eta$, where $0<\eta<1$. The zero corrector gives
$c_j(g,0)\leq\beta_3$. Coercivity and Poincar\'e's inequality on $jQ$ yield
\[
 \int_{jQ}\bigl(|\nabla\varphi|^p+j^{-p}|\varphi|^p\bigr)\,dx\leq Cj^n,
\]
where $C$ depends only on the growth data and the dimensions.
For $L\geq4J$ use on $LQ$ the corrector $\rho\varphi$, where
$\rho(x)=\min\{1,\dist(x,\partial(LQ))/j\}$. Its zero trace makes it admissible.
On each tile $jz+jQ$, $z\in\Z^n$, contained in $LQ$ and at distance at least
$j$ from the boundary, the energy is at most $j^n(c_j(g,0)+\eta)$ by periodicity.
At most $C(L/j)^{n-1}$ other tiles meet $LQ$, since they lie in a strip of
width $Cj$ about its boundary. On the part of each such tile in $LQ$, upper
growth and $|\nabla\rho|\leq1/j$ bound the energy by
\[
 C\int_{jz+jQ}\bigl(1+|\nabla\varphi|^p+j^{-p}|\varphi|^p\bigr)\,dx\leq Cj^n.
\]
Summing, dividing by $L^n$ and letting $\eta\downarrow0$ yields
\[
 0\leq c_L(g,0)-g_{\rm hom}(0)\leq\varepsilon+C\frac{J}{L}.
\]
The normalization above gives \eqref{eq:uniformJ} on letting $L\to\infty$
and then $\varepsilon\downarrow0$.
\end{proof}

\begin{corollary}[Continuity uniform in the period]\label{cor:all-periods}
Under the hypotheses of Theorem~\ref{thm:main}, for every $0<R<\infty$,
\begin{equation}\label{eq:all-periods}
 \lim_{k\to\infty}\sup_{\substack{j\in\N\\|\xi|\leq R}}
 |c_j(f_k,\xi)-c_j(f,\xi)|=0,\qquad
 \lim_{k\to\infty}\sup_{|\xi|\leq R}
 |(f_k)_{\rm hom}(\xi)-f_{\rm hom}(\xi)|=0.
\end{equation}
\end{corollary}

\begin{proof}
Let $\xi_k\to\xi$. The densities $f_k(x,A+\xi_k)$ satisfy common two-sided
growth bounds since the shifts are bounded. The density $f(x,A+\xi)$ has
uniform upper $p$-growth. The corresponding functionals on $Q$ satisfy
\[
 \bigl[u\mapsto F_k(u+\xi_k x)\bigr]\xrightarrow{\Gamma}
 \bigl[u\mapsto F(u+\xi x)\bigr].
\]
Indeed, adding $\xi_k x$ to a weakly convergent sequence gives the lower
bound, and subtracting $\xi_k x$ from a recovery sequence for $u+\xi x$
gives the upper bound. Theorem~\ref{thm:main} at zero therefore yields
\[
 c_j(f_k,\xi_k)\to c_j(f,\xi)\quad\text{for each fixed }j,\qquad
 (f_k)_{\rm hom}(\xi_k)\to f_{\rm hom}(\xi).
\]
These convergences are locally uniform in the matrix. Indeed, writing
$H_k,H$ for either pair of functions, for any $\zeta_\ell\to\zeta$ choose
strictly increasing $k_\ell$ with
$|H_{k_\ell}(\zeta_\ell)-H(\zeta_\ell)|<1/\ell$ by pointwise convergence.
The preceding argument applies along every subsequence, so
$H_{k_\ell}(\zeta_\ell)\to H(\zeta)$. Thus $H$ is continuous, and compactness
of the closed ball gives uniform convergence there by extraction of a
convergent subsequence of matrices.

Given $\varepsilon>0$, Corollary~\ref{cor:uniform} provides $J$ such that
\[
 0\leq c_j(f_k,\xi)-(f_k)_{\rm hom}(\xi)\leq\varepsilon
 \qquad(k\in\N,\ j\geq J,\ |\xi|\leq R),
\]
since $b$ is bounded on this ball. Passing to the limit for each fixed
$j,\xi$ gives the same estimate for $f$, for which no pointwise coercivity
is assumed. Thus for $j\geq J$ and $|\xi|\leq R$,
\[
 |c_j(f_k,\xi)-c_j(f,\xi)|
 \leq |(f_k)_{\rm hom}(\xi)-f_{\rm hom}(\xi)|+\varepsilon.
\]
Uniform convergence on the ball for the homogenized densities and for
the finitely many periods $j<J$ proves \eqref{eq:all-periods}.
\end{proof}

\begin{remark}[Mixtures]\label{rem:mixtures}
For fixed constituents $W^{(1)},\ldots,W^{(N)}\in\mathcal F(\alpha,p)$,
every partition $\chi\in\mathcal X(Q)$ gives $W_\chi\in\mathcal F(\alpha,p,Q)$.
Thus for each $\tau>0$ a single $L_0$ gives
\[
 0\leq c_L(W_\chi,\xi)-(W_\chi)_{\rm hom}(\xi)\leq\tau b(\xi)
 \qquad(L\geq L_0)
\]
for all matrices and all such partitions, in particular those with prescribed
volume fractions. No regularity of the interfaces is required.
\end{remark}

\begin{remark}[Positive tolerance]\label{rem:sharp}
For the equal-volume mixture of Theorem~\ref{thm:nostab}, even at $\xi=0$
no finite family of periods suffices for zero tolerance. Indeed, for every
$J\in\N$ the constant $\min_{j\leq J}\delta_j$ is a quasiconvex minorant, so
\[
 \min_{1\leq j\leq J}c_j(f,0)
 \geq\mathcal Q\!\left[\min_{1\leq j\leq J}c_j(f,\cdot)\right](0)
 \geq\min_{1\leq j\leq J}\delta_j>0=f_{\rm hom}(0).
\]
Corollary~\ref{cor:two-family} gives the order of this error as $J\to\infty$.
\end{remark}

\section{A two-phase mixture with a positive gap on every finite supercell}\label{sec:example}

We work in dimension $m=n=2$. Both phases are homogeneous, and their interfaces are the edges of a periodic triangulation. We first construct a zero-energy deformation on the plane. Its values on adjacent cells differ by an irrational rotation. The cost of imposing affine periodicity on $LQ$ is determined, up to multiplicative constants, by the discrepancy of that rotation after $L$ cells.

\subsection{The triangulation and the two constituents}
Identify $\R^2$ with $\mathbb C$ and write $R_w$ for multiplication by $w$ when $|w|=1$. Set
\[
 \beta=\sqrt2,\qquad z=e^{2\pi i\beta},\qquad d=z-1,\qquad \JJ=R_i .
\]
Split $Q$ along the diagonal from $(0,0)$ to $(1,1)$. Denote the lower-right open triangle $\{0<x_2<x_1<1\}$ by $T_+$ and the upper-left one by $T_-$. Extend both labels by integer translations. The edges are a null set. Define $v:\R^2\to\mathbb C$ by continuous affine interpolation on this triangulation from the vertex values
\begin{equation}\label{eq:vertices}
 v(k,h)=z^{k+h}\qquad ((k,h)\in\Z^2).
\end{equation}
The two off-diagonal vertices of $\overline Q$ both map to $z$. Thus $v$ maps each half of the unit square onto the triangle with vertices $1,z,z^2$, with opposite orientations (Figure~\ref{fig:two-phase-geometry}). Writing complex vectors as real columns, set
\begin{equation}\label{eq:two-prototypes}
 P_+=(d\mid zd),\qquad P_-=(zd\mid d).
\end{equation}
On $(k,h)+T_s$, $s\in\{+,-\}$, evaluation along the horizontal and vertical sides gives $\nabla v=R_{z^{k+h}}P_s$. The two determinants are $\pm|d|^2\sin(2\pi\beta)$, respectively, and are nonzero. The affine interpolation in \eqref{eq:vertices} gives on the whole plane
\begin{equation}\label{eq:rotation-law}
 v(x+e_1)=v(x+e_2)=R_zv(x).
\end{equation}
Every edge maps to a nondegenerate segment, of length $|z-1|$ on a coordinate edge and $|z^2-1|$ on a diagonal.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line join=round,line cap=round]
  \pgfmathsetmacro{\turnangle}{360*(sqrt(2)-1)}
  \begin{scope}
    \node[font=\small\bfseries] at (0,2.35) {(a) Unit cell};
    \coordinate (A) at (-1.35,-1.35);
    \coordinate (B) at (1.35,-1.35);
    \coordinate (C) at (1.35,1.35);
    \coordinate (D) at (-1.35,1.35);
    \fill[teal!13] (A)--(B)--(C)--cycle;
    \fill[orange!17] (A)--(C)--(D)--cycle;
    \draw[thick] (A)--(B)--(C)--(D)--cycle;
    \draw[thick] (A)--(C);
    \node at (0.50,-0.50) {$T_+$};
    \node at (-0.50,0.50) {$T_-$};
    \node[below] at (A) {$(0,0)$};
    \node[below] at (B) {$(1,0)$};
    \node[above] at (C) {$(1,1)$};
    \node[above] at (D) {$(0,1)$};
  \end{scope}
  \begin{scope}[xshift=4.75cm]
    \node[font=\small\bfseries] at (0,2.35) {(b) Folded image};
    \coordinate (U) at (0:1.55);
    \coordinate (V) at (\turnangle:1.55);
    \coordinate (W) at ({2*\turnangle}:1.55);
    \draw[black!25] (0,0) circle[radius=1.55];
    \fill[black!6] (U)--(V)--(W)--cycle;
    \draw[thick] (U)--(V)--(W)--cycle;
    \draw[very thick] (U)--(W);
    \foreach \pt in {U,V,W} {\fill (\pt) circle[radius=1.3pt];}
    \node[right] at (U) {$1$};
    \node[above left] at (V) {$z$};
    \node[below right] at (W) {$z^2$};
  \end{scope}
  \begin{scope}[xshift=9.55cm]
    \node[font=\small\bfseries] at (0,2.35) {(c) Neighboring cell image};
    \coordinate (U) at (0:1.55);
    \coordinate (V) at (\turnangle:1.55);
    \coordinate (W) at ({2*\turnangle}:1.55);
    \coordinate (X) at ({3*\turnangle}:1.55);
    \fill[black!6] (V)--(W)--(X)--cycle;
    \draw[black!25] (0,0) circle[radius=1.55];
    \draw[black!60,dashed] (W)--(U)--(V);
    \draw[thick] (W)--(X)--(V);
    \draw[very thick] (V)--(W);
    \foreach \pt in {U,V,W,X} {\fill (\pt) circle[radius=1.3pt];}
    \node[right] at (U) {$1$};
    \node[above left] at (V) {$z$};
    \node[below right] at (W) {$z^2$};
    \node[above] at (X) {$z^3$};
  \end{scope}
\end{tikzpicture}
\caption{The reference deformation $v$ sends $(1,0)$ and $(0,1)$ to $z$, so the two half-cells fold onto the same triangle in (b) along the chord $[1,z^2]$. Translating the square by $e_1$ rotates its image by $z$. In (c) the neighboring image has vertices $z,z^2,z^3$ and shares the chord $[z,z^2]$ with the first image, whose other edges are dashed.}
\label{fig:two-phase-geometry}
\end{figure}

For $B=(B_1\mid B_2)\in\R^{2\times2}$ put $D(B)=B_2-\JJ B_1$ and define
\begin{equation}\label{eq:two-densities}
 g(B)=|D(B)|^2+|D(B)|^4+(\det B-1)^2,\qquad
 W_s(A)=g(AP_s^{-1}),\quad s\in\{+,-\}.
\end{equation}
Let $f$ equal $W_s$ on every translate of $T_s$, with $W_+$ assigned on all triangle edges. The nonnegative densities $W_s$ are polyconvex, since each is convex as a function of $(A,\det A)$. They are invariant under left multiplication by proper rotations. The equations $D(B)=0$ and $\det B=1$ are equivalent to $B\in\SO(2)$. Consequently the two zero sets are $\SO(2)P_+$ and $\SO(2)P_-$, which are distinct by the signs of their determinants, and $f(x,\nabla v)=0$ a.e.

For coercivity, the identity $\det B=|B_1|^2+\det(B_1,D(B))$ and Young's inequality give
\[
 |B_1|^2\leq 2|\det B|+|D(B)|^2,\qquad |B|^4\leq C(1+g(B)).
\]
The upper quartic bound follows from \eqref{eq:two-densities}. Since $P_+$ and $P_-$ are fixed invertible matrices, both constituents belong to $\mathcal F(\alpha,4)$ for common $\alpha$. Their fractions are exactly $1/2$.

\subsection{Rigidity and the cost of affine periodicity}

\begin{lemma}[Rigidity of zero-energy deformations]\label{lem:two-rigidity}
Let $L\in\N$. Every $u\in W^{1,4}(LQ;\R^2)$ of zero energy has the form
$u=Rv+b$ for a single $R\in\SO(2)$ and $b\in\R^2$. No such map is
affine-periodic on $LQ$. The minimum
\begin{equation}\label{eq:two-gap}
 \delta_L=\min_{\xi\in\R^{2\times2}}c_L(f,\xi)
\end{equation}
is attained by an affine-periodic map and is strictly positive.
\end{lemma}

\begin{proof}
On each triangle $T$ the restriction $v_T=v|_T$ is affine and invertible
onto its image. If $u$ has zero energy, the well condition gives
$\nabla(u\circ v_T^{-1})\in\SO(2)$ almost everywhere on $v(T)$.
Rigidity \cite[Theorem~3.1]{FJM2002} gives $u=R_Tv+b_T$ on $T$.
On a shared edge the two rigid motions agree on a nondegenerate image
segment. Two distinct points determine a proper planar rigid motion
through their images, so the motions coincide. The triangles are connected
through shared edges, giving a single pair $R,b$ on $LQ$.

By \eqref{eq:rotation-law} the traces satisfy
\[
 u(L,t)-u(0,t)=R(R_{z^L}-I)v(0,t).
\]
For $0\leq t\leq1$ one has $v(0,t)=1+td$. Since $z^L\ne1$, the difference
varies with $t$, whereas affine periodicity requires the constant $L\xi e_1$.

For attainment, subtract the mean from each map of a minimizing sequence
with arbitrary slopes. Coercivity and Poincar\'e's inequality give a uniform
$W^{1,4}(LQ)$ bound. The slopes are the averages of the gradients, so
after extraction the maps converge weakly and the slopes converge.
The affine-periodic trace conditions pass to the limit. The determinants
of the gradients converge weakly in $L^2$
\cite[Chapter~4, Theorem~2.6]{Dacorogna1989}. On each triangle the density
in \eqref{eq:two-densities} is a convex continuous function of the gradient
and its determinant. Weak lower semicontinuity and summation over the
finitely many triangles give attainment. The trace argument excludes
zero energy for the minimizer.
\end{proof}

\begin{lemma}[Periodic approximation and upper bound]\label{lem:two-upper}
For every $L\in\N$ there is an $L$-periodic map $v_L$ with
\begin{equation}\label{eq:two-upper}
 c_L(f,0)\leq \fint_{LQ}f(x,\nabla v_L)\,dx
 \leq C\,\frac{\dist(\beta L,\Z)^2}{L^2},
\end{equation}
where $C$ is independent of $L$. In particular $f_{\rm hom}(0)=0$.
\end{lemma}

\begin{proof}
Choose the integer $k_L$ nearest to $\beta L$ and put
$z_L=e^{2\pi i k_L/L}$. Use $z_L$ in place of $z$ in the interpolation
\eqref{eq:vertices} to define $v_L$. Since $z_L^L=1$, this map is
$L$-periodic in both variables. Write $P_\pm(w)$ for the matrices in
\eqref{eq:two-prototypes} with $z=w$ and $d=w-1$. The same column swap
takes $P_+(w)$ to $P_-(w)$ for every $w$, so
\[
 P_-(z_L)P_-^{-1}=P_+(z_L)P_+^{-1}.
\]
Rotation invariance of $g$ gives the constant energy density
$g(P_+(z_L)P_+^{-1})$ in both phases, even when $P_+(z_L)$ is singular.
Since $|P_+(z_L)P_+^{-1}-I|\leq C|z_L-z|$ and $g(I+E)\leq C|E|^2$
for bounded $E$ by \eqref{eq:two-densities}, the estimate follows from
$|z_L-z|\leq2\pi\dist(\beta L,\Z)/L$. Letting $L\to\infty$ gives the
last assertion.
\end{proof}

\begin{lemma}[Quantitative incompatibility and lower bound]\label{lem:two-lower}
There is $c>0$ such that, for every $L\in\N$, every $\xi\in\R^{2\times2}$
and every $\xi$-affine-periodic map $u\in W^{1,4}(LQ;\R^2)$,
\[
 \fint_{LQ} f(x,\nabla u)\,dx
 \geq c\,\frac{\dist(\beta L,\Z)^2}{L^2}.
\]
\end{lemma}

\begin{proof}
We first show that
\begin{equation}\label{eq:coercive-well}
 \dist(B,\SO(2))^2\leq Cg(B).
\end{equation}
Write the real-linear map $B$ as $Bw=\lambda w+\mu\overline w$,
with $\lambda,\mu\in\mathbb C$. Then $|D(B)|=2|\mu|$,
$\det B=|\lambda|^2-|\mu|^2$, and the squared Frobenius distance from
$\SO(2)$ equals $2((|\lambda|-1)^2+|\mu|^2)$. The inequality
$\big||\lambda|-1\big|\leq|\det B-1|+|\mu|^2$ gives \eqref{eq:coercive-well}.

Extend $u$ to the plane by affine periodicity and set
$E_T=\int_T f(x,\nabla u)\,dx$. Apply geometric rigidity
\cite[Theorem~3.1]{FJM2002} to $u\circ v_T^{-1}$ on $v(T)$.
The image triangles are congruent. On $T=(k,h)+T_s$,
$\nabla v=R_{z^{k+h}}P_s$, and right multiplication by a rotation
preserves the distance to $\SO(2)$. A change of variables and
\eqref{eq:coercive-well} therefore give a rotation $R_T$ satisfying
$\|\nabla u-R_T\nabla v\|_{L^2(T)}^2\leq C E_T$.
Poincar\'e's inequality and the trace inequality yield a vector $b_T$ with
\[
 \|u-R_Tv-b_T\|_{L^2(e)}^2\leq C E_T
 \qquad\text{on every edge } e\subset\partial T .
\]
All constants are independent of $T$, $L$ and $\xi$.

For adjacent triangles $T,S$, subtract the two approximations on their
shared edge $e$ and remove the edge mean. If $d_e$ is the difference of the
endpoint values of $v$ on $e$, the squared $L^2(e)$ norm of the resulting
affine function is $|e|\,|(R_T-R_S)d_e|^2/12$. The two possible chord
lengths $|d_e|$ are strictly positive. For planar rotations $R_1,R_2$ and
$\eta\in\R^2$ we have
$|(R_1-R_2)\eta|=|R_1-R_2|\,|\eta|/\sqrt2$ in the Frobenius matrix norm. It follows that
\begin{equation}\label{eq:two-edges}
 |R_T-R_S|^2\leq C(E_T+E_S).
\end{equation}

Choose these rotations and shifts on $LQ$ and extend them horizontally by
$R_{T+Le_1}=R_TR_{z^{-L}}$ and $b_{T+Le_1}=b_T+L\xi e_1$.
This preserves the trace estimate by \eqref{eq:rotation-law} and affine
periodicity. In one horizontal row, start at the upper-left triangle of
the first square. In each square cross the diagonal into its lower-right
triangle, then cross the vertical edge into the upper-left triangle of
the next square. After $2L$ edges the terminal triangle is the translate
of the initial one by $Le_1$. The initial and final rotations differ by
a matrix of norm $\sqrt2\,|1-z^L|$. Telescoping and applying
Cauchy--Schwarz and \eqref{eq:two-edges} yield
\[
 |1-z^L|^2\leq C L\sum_{T\text{ in the row}}E_T ,
\]
where the translated boundary triangle has the energy of its periodic copy.
Summing over the $L$ disjoint rows gives
$\int_{LQ} f(x,\nabla u)\,dx\geq c|1-z^L|^2$. Divide by $L^2$ and use
$|1-z^L|=2\sin(\pi\dist(\beta L,\Z))\geq4\dist(\beta L,\Z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nostab}]
The construction gives the claimed fractions, polyconvexity, frame
indifference and growth. Lemma~\ref{lem:two-rigidity} gives attainment
and positivity of $\delta_L$. Lemmas~\ref{lem:two-upper}
and~\ref{lem:two-lower} give \eqref{eq:two-rate} and $f_{\rm hom}(0)=0$.
The constant $\delta_L$ is a quasiconvex minorant of $c_L(f,\cdot)$.
Likewise $\min_{j\leq J}\delta_j$ is a quasiconvex minorant of
$\min_{j\leq J}c_j(f,\cdot)$, proving the assertion for finite families.
\end{proof}

\begin{corollary}[Error for a finite family of periods]\label{cor:two-family}
For the fixed mixture of Theorem~\ref{thm:nostab} there are constants $c,C>0$ such that for every $J\geq1$,
\[
 c J^{-4}\leq
 \mathcal Q\!\left[\min_{1\leq j\leq J}c_j(f,\cdot)\right](0)
 \leq \min_{1\leq j\leq J}c_j(f,0)\leq C J^{-4}.
\]
\end{corollary}
\begin{proof}
For $j\geq1$ let $k$ be the nearest integer to $j\sqrt2$. Then $|2j^2-k^2|\geq1$ gives $|j\sqrt2-k|\geq c/j$. By \eqref{eq:two-rate}, $\min_{j\leq J}\delta_j\geq cJ^{-4}$. For the reverse bound write $(1+\sqrt2)^r=p_r+q_r\sqrt2$, $r\geq1$. Then $|p_r^2-2q_r^2|=1$, hence $|q_r\sqrt2-p_r|\leq1/q_r$. The sequence starts with $q_1=1,q_2=2$ and satisfies $q_{r+2}=2q_{r+1}+q_r$. Taking $q_r\leq J<q_{r+1}\leq3q_r$ gives $c_{q_r}(f,0)\leq Cq_r^{-4}\leq C'J^{-4}$ by \eqref{eq:two-upper}.
\end{proof}
Figure~\ref{fig:two-phase-rate} plots the arithmetic factor in \eqref{eq:two-rate} and its minimum over the available periods.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=.86\linewidth,height=5.8cm,
  xmode=log,ymode=log,
  xmin=.93,xmax=43,ymin=0.00000010,ymax=.35,
  xtick={1,2,5,10,20,40},xticklabels={1,2,5,10,20,40},
  ytick={0.0000001,0.00001,0.001,0.1},
  xlabel={Period $L$},ylabel={Arithmetic scale $a_L$},
  tick label style={font=\footnotesize},label style={font=\small},
  tick align=outside,minor tick num=0,
  xmajorgrids=false,ymajorgrids=true,major grid style={black!13},
  axis line style={black!60},
  legend style={at={(.5,1.04)},anchor=south,legend columns=2,
    draw=none,fill=none,font=\footnotesize,
    /tikz/every even column/.append style={column sep=1em}},
  legend cell align={left}]
  \addplot[black!65,thick,no marks] coordinates {
    (1,1.7157287525e-1) (2,1.7157287525e-1) (2,7.3593128807e-3) (3,7.3593128807e-3)
    (3,6.5416114495e-3) (5,6.5416114495e-3) (5,2.0202535533e-4) (12,2.0202535533e-4)
    (12,6.0177206751e-6) (17,6.0177206751e-6) (17,5.9968981122e-6) (29,5.9968981122e-6)
    (29,1.7678570746e-7) (40,1.7678570746e-7)
  };
  \addlegendentry{best through $L$}
  \addplot[only marks,mark=*,mark size=1.6pt,color=teal] coordinates {
    (1,1.7157287525e-1) (2,7.3593128807e-3) (3,6.5416114495e-3) (4,7.3593128807e-3)
    (5,2.0202535533e-4) (6,6.5416114495e-3) (7,2.0614832177e-4) (8,1.5377034740e-3)
    (9,9.1390623081e-4) (10,2.0202535533e-4) (11,1.6266615262e-3) (12,6.0177206751e-6)
    (13,8.7605212658e-4) (14,2.0614832177e-4) (15,2.0202535533e-4) (16,5.4225817735e-4)
    (17,5.9968981122e-6) (18,6.4133908708e-4) (19,4.6772867602e-5) (20,2.0202535533e-4)
    (21,2.0614832177e-4) (22,2.6241576649e-5) (23,4.2308566662e-4) (24,6.0177206751e-6)
    (25,2.0202535533e-4) (26,7.8559162966e-5) (27,4.6323745417e-5) (28,2.0614832177e-4)
    (29,1.7678570746e-7) (30,2.0202535533e-4) (31,2.6432722369e-5) (32,6.3418325670e-5)
    (33,1.0057807039e-4) (34,5.9968981122e-6) (35,2.0202535533e-4) (36,6.0177206751e-6)
    (37,7.7583629167e-5) (38,4.6772867602e-5) (39,1.5659052875e-5) (40,1.1634723668e-4)
  };
  \addlegendentry{individual period}
\end{axis}
\end{tikzpicture}
\caption{The arithmetic scale of the two-phase example.
The dots show $a_L=\dist(\sqrt{2}\,L,\Z)^2/L^2$, which is comparable to
both $\delta_L$ and $c_L(f,0)$ with constants independent of $L$.
The staircase gives $\min_{1\leq j\leq L}a_j$.
For $1\leq L\leq40$ the running minimum decreases at $L=2,3,5,12,17,29$.
The four largest drops on the logarithmic scale correspond to the
continued-fraction convergents $3/2$, $7/5$, $17/12$ and $41/29$ of $\sqrt{2}$.}
\label{fig:two-phase-rate}
\end{figure}

\begin{remark}[Minimal number of constituents]\label{rem:minimal}
For a single autonomous density $W$, dilation takes a periodic corrector
$\varphi$ on $LQ$ to the periodic corrector $x\mapsto\varphi(Lx)/L$ on $Q$
with the same normalized energy. The inverse dilation gives
$c_L(W,\xi)=c_1(W,\xi)=W_{\rm hom}(\xi)$ for every $L$ and $\xi$.
Thus two homogeneous constituents are necessary for the gap in
Theorem~\ref{thm:nostab}.
\end{remark}

\begin{remark}[Rectangular test domains]\label{rem:rectangular}
On $D=(0,a)\times(0,b)$, $a,b>0$, the infimum over all slopes and
$D$-periodic correctors is attained and positive for the restriction of the
same $f$. Indeed, the proof of Lemma~\ref{lem:two-rigidity} applies on
each nonempty intersection $T\cap D$, and shared segments propagate a single
rigid motion across $D$. Set $N=\lceil a\rceil$. For
$0<t<\min\{b,a-N+1\}$, the derivatives of $v(a,t)$ and $v(0,t)$ with
respect to $t$ are $z^Nd$ and $d$, respectively. Since $z^N\ne1$, the
trace difference cannot be constant. Attainment follows by the same
direct method. Integer side lengths give rectangular supercells of
the periodic partition.
\end{remark}

\begin{remark}[The same constituents in horizontal layers]\label{rem:layered}
The triangular arrangement matters. Arrange the materials \eqref{eq:two-densities} in horizontal layers with any one-periodic choice of labels. The matrices $P_+$ and $R_{\bar z}P_-$ belong to the respective wells and have the same first column $d$. Write $b(t)=zd$ on the $+$ layers and $b(t)=\bar z d$ on the $-$ layers. The map $u(x)=d x_1+\int_0^{x_2}b(t)\,dt$ has zero energy and is affine-periodic already on $Q$, with slope $(d\mid\int_0^1 b(t)\,dt)$. The wells in the triangular example have opposite Jacobian signs and hence allow folds of the reference deformation.
\end{remark}

\section*{Origin of the results and use of artificial intelligence}

This project goes back to the work on the convex case that J.-F.~Babadjian
and I completed in~\cite{BB2009}. I could not extend that result, and the
counterexamples to the cell formula found with A.~Gloria in~\cite{BG2010}
convinced me that Theorem~\ref{thm:gclosure} should fail for nonconvex
constituents. I constructed two candidate counterexamples, but could not
complete either of them.

In September~2026 I asked ChatGPT~6 Astra (OpenAI) to help me complete one
of them. Instead, it identified an obstruction. This was the turning point:
I returned to the positive statement, which I had discarded at the outset,
and proved it with the help of the same system. A modification of the failed
counterexample gave a first version of Theorem~\ref{thm:nostab}, for a
single density whose wells vary with~$x$ rather than for a mixture.

The paper was then written with Claude Fable~5.2 (Anthropic). At this stage
that system found a better example for Theorem~\ref{thm:nostab}, a mixture
of four phases, and removed the decomposition lemma of~\cite{FMP1998} from
the proof of Theorem~\ref{thm:gclosure}. ChatGPT~6.2 Astra then found the
present example, which has only two phases, and simplified the proof of
Theorem~\ref{thm:gclosure} further. ChatGPT~6.3 Astra provided additional
simplifications.

In its present form, the proofs and the text are almost entirely the work
of these systems.

\section*{Acknowledgments}

This work was supported in part by a grant of access to OpenAI models
through the ChatGPT for Academic Researchers program.


\begin{thebibliography}{10}
\bibitem{BB2009}
J.-F.~Babadjian and M.~Barchiesi,
\emph{A variational approach to the local character of $G$-closure: the convex case},
Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire \textbf{26} (2009), 351--373.
\href{https://doi.org/10.1016/j.anihpc.2007.08.002}{doi:10.1016/j.anihpc.2007.08.002}.

\bibitem{BG2010}
M.~Barchiesi and A.~Gloria,
\emph{New counterexamples to the cell formula in nonconvex homogenization},
Arch. Ration. Mech. Anal. \textbf{195} (2010), 991--1024.
\href{https://doi.org/10.1007/s00205-009-0226-9}{doi:10.1007/s00205-009-0226-9}.

\bibitem{BD1998}
A.~Braides and A.~Defranceschi,
\emph{Homogenization of Multiple Integrals}, Oxford Lecture Series in Mathematics and its Applications, vol.~12, Clarendon Press, Oxford University Press, 1998.

\bibitem{Braides2006}
A.~Braides,
\emph{A handbook of $\Gamma$-convergence},
in: Handbook of Differential Equations: Stationary Partial Differential Equations, vol.~3, Elsevier, 2006, pp.~101--213.
\href{https://doi.org/10.1016/S1874-5733(06)80006-9}{doi:10.1016/S1874-5733(06)80006-9}.

\bibitem{Dacorogna1989}
B.~Dacorogna,
\emph{Direct Methods in the Calculus of Variations}, Applied Mathematical Sciences, vol.~78, Springer, Berlin, 1989.

\bibitem{DalMaso1993}
G.~Dal Maso,
\emph{An Introduction to $\Gamma$-Convergence}, Progress in Nonlinear Differential Equations and their Applications, vol.~8, Birkh\"auser, Boston, 1993.

\bibitem{DMS2008}
L.~Diening, J.~M\'alek and M.~Steinhauer,
\emph{On Lipschitz truncations of Sobolev functions (with variable exponent) and their selected applications},
ESAIM Control Optim. Calc. Var. \textbf{14} (2008), 211--232.
\href{https://doi.org/10.1051/cocv:2007049}{doi:10.1051/cocv:2007049}.

\bibitem{FJM2002}
G.~Friesecke, R.~D.~James and S.~M\"uller,
\emph{A theorem on geometric rigidity and the derivation of nonlinear plate theory from three-dimensional elasticity},
Comm. Pure Appl. Math. \textbf{55} (2002), 1461--1506.
\href{https://doi.org/10.1002/cpa.10048}{doi:10.1002/cpa.10048}.

\bibitem{FMP1998}
I.~Fonseca, S.~M\"uller and P.~Pedregal,
\emph{Analysis of concentration and oscillation effects generated by gradients},
SIAM J. Math. Anal. \textbf{29} (1998), 736--756.
\href{https://doi.org/10.1137/S0036141096306534}{doi:10.1137/S0036141096306534}.

\bibitem{Muller1987}
S.~M\"uller,
\emph{Homogenization of nonconvex integral functionals and cellular elastic materials},
Arch. Rational Mech. Anal. \textbf{99} (1987), 189--212.
\href{https://doi.org/10.1007/BF00284506}{doi:10.1007/BF00284506}.

\bibitem{Rindler2018}
F.~Rindler,
\emph{Calculus of Variations}, Universitext, Springer, 2018.

\end{thebibliography}
\end{document}